\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremSS}{Theorem SS}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\slt}{\mathfrak{sl}_2}
\newcommand{\Ein}{\mathrm{Ein}}
\newcommand{\erf}{\mathrm{erf}}
\newcommand{\erfc}{\mathrm{erfc}}
\newcommand{\Ai}{\mathrm{Ai}}
\newcommand{\Bi}{\mathrm{Bi}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Ga}{\mathbb{G}_a}

\hypersetup{pdftitle={Constant elimination and the transcendence of spectra},pdfauthor={Shawn Krisman}}

\begin{document}

\title[Constant elimination and transcendence of spectra]{Constant elimination and the transcendence of spectra}

\author{Shawn Krisman}


\begin{abstract}
Many classical functions are linear combinations of E-functions whose coefficients involve a single transcendental
constant, such as $\Gamma(1/3)$, $\sqrt\pi$, Euler's constant $\gamma$ or $\log r$. Two special points of such a
function express the constant in two ways, and the difference is a polynomial relation among values of E-functions at
algebraic points, which the Siegel--Shidlovskii theorem forbids once the transcendence degree of the functions is
known. We compute these transcendence degrees for several scalings of the Airy, Bessel, error-function and
exponential-integral systems, using differential Galois groups and exponential parts at infinity. Consequences:
every eigenvalue of a particle in a box in a uniform field, $-\psi''+(Fx+G)\psi=E\psi$ on $[a,b]$ with algebraic
data and algebraic separated boundary conditions, is transcendental; the Dirichlet Laplacian of a planar annulus
$r<|z|<1$ with algebraic $r$ has at most one algebraic eigenvalue; the zeros of $\Ai,\Ai',\Bi,\Bi'$ contain at most one
algebraic number, so the $|x|$ potential and the quantum bouncer have at most one algebraic eigenvalue; the normal
distribution function takes algebraic values at nonzero algebraic points for at most one pair $\pm x$; and, with
$\delta(x)=\int_0^\infty e^{-t}(1+xt)^{-1}\,dt$ and $\rho$ the multiplicative rank of distinct positive algebraic numbers
$x_1,\dots,x_m$, the numbers $\gamma,\delta(x_1),\dots,\delta(x_m)$ generate a field of transcendence degree at least
$m-\rho$ over the field generated by the exponentials of algebraic numbers, so at most $1+\rho$ of them are algebraic.
This extends results of Rivoal (one point) and Yu (powers of $2$) on Gompertz's constant.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Siegel \cite[Teil~I]{Sie29} proved that the nonzero zeros of $J_\nu$, for rational $\nu$, are transcendental. The reason is
that $J_\nu(x)=(x/2)^\nu j_\nu(x)/\Gamma(\nu+1)$ with $j_\nu$ an E-function, and the constant $\Gamma(\nu+1)$ is a
common factor that does not affect the zeros. Most functions of mathematical physics are not of this form. The Airy
function is a combination $c_1f-c_2g$ of two E-function solutions (in the variable $z^{3/2}$) with $c_2/c_1$ a
transcendental multiple of $\pi/\Gamma(1/3)^2$; the Bessel function $Y_n$ of integer order contains $\gamma$ and
$\log x$; the error function carries the factor $2/\sqrt\pi$; and Gompertz's constant is tied to $\gamma$ by an
identity of Rivoal \cite{Riv12}. A single zero or algebraic value of such a function only says that the constant
equals some ratio of E-function values, and nothing in the present theory excludes that.

Two such points, however, give the constant twice. Subtracting eliminates the constant and leaves a polynomial
relation, with algebraic coefficients, among values of E-functions at algebraic points. The Siegel--Shidlovskii
theorem \cite{Shi89,Beu06} then forbids the relation provided the transcendence degree of the corresponding
functions over $\CC(z)$ is large enough. The functions in question are one differential system evaluated at several
scalings $a_1z,\dots,a_mz$, and the main technical work is to show that the scaled systems are independent. For the
Airy and Bessel systems we do this with their differential Galois groups: each is $\SL$, and a Goursat-type argument
shows that the group of the direct sum is the full product as soon as the exponential parts at infinity differ
(Lemma~\ref{lem:product}). For the error function and the exponential integral we use Ostrowski's theorem.

\subsection*{Results}
$\Qbar$ denotes the field of algebraic numbers in $\CC$.

\begin{theorem}[Particle in a box in a uniform field]\label{thm:box}
Let $F\ne0$, $G$ and $a<b$ be real algebraic numbers and let $(\alpha_0,\beta_0),(\alpha_1,\beta_1)$ be nonzero pairs of
real algebraic numbers. Then every eigenvalue $E$ of
\[
-\psi''+(Fx+G)\psi=E\psi\ \text{ on }[a,b],
\]
\[
\alpha_0\psi(a)+\beta_0\psi'(a)=0,\qquad\alpha_1\psi(b)+\beta_1\psi'(b)=0,
\]
is transcendental. Equivalently, $\Ai(u)\Bi(v)\ne\Bi(u)\Ai(v)$ for distinct real algebraic $u,v$, and similarly for the
Neumann and Robin cross products.
\end{theorem}

For Dirichlet conditions the Gamma constants cancel completely, because the Wronskian of $\Ai$ and $\Bi$ is $1/\pi$
(see \eqref{eq:cross}); this is why we obtain every eigenvalue and not just all but one. When a constant survives,
the method gives ``at most one''.

\begin{theorem}[Airy zeros]\label{thm:airy}
Among all complex zeros of $\Ai$, $\Ai'$, $\Bi$ and $\Bi'$ at most one is an algebraic number.
\end{theorem}

\begin{corollary}\label{cor:airy}
Let $F>0$ be algebraic. The operator $-d^2/dx^2+F|x|$ on $L^2(\RR)$ has at most one algebraic eigenvalue, and so does
the quantum bouncer $-d^2/dx^2+Fx$ on $(0,\infty)$ with Dirichlet or with Neumann condition at $0$.
\end{corollary}

\begin{theorem}[Annulus]\label{thm:annulus}
Let $r\in(0,1)$ be algebraic. Among the eigenvalues of the Dirichlet Laplacian on the annulus $\{r<|z|<1\}\subset\RR^2$,
taken over all angular modes and counted as numbers, at most one is algebraic.
\end{theorem}

The eigenvalues are $k^2$ with $J_n(k)Y_n(rk)=Y_n(k)J_n(rk)$. Binyamini, Kiro, Kozma and Pila remark
\cite[\S8]{BKKP} that nothing seems to be known about $Y_n$ at algebraic points; the exception is a theorem of
Mahler \cite[Thm.~3]{Mah68} on the combination $\frac\pi2Y_0(\alpha)/J_0(\alpha)-\log(\alpha/2)-\gamma$. In the cross
product, $\gamma$ cancels and $\log r$ survives (identity \eqref{eq:annulus}), and two eigenvalues eliminate $\log r$.

\begin{theorem}[Error function]\label{thm:erf}
There is $z_0\in\CC$ such that $\{z\in\Qbar\setminus\{0\}:\erf(z)\in\Qbar\}\subseteq\{z_0,-z_0\}$.
\end{theorem}

\begin{corollary}\label{cor:erf}
\begin{enumerate}[label=(\alph*)]
\item The standard normal distribution function $\Phi$ takes algebraic values at nonzero algebraic points for at most
one pair $\pm x$. Equivalently, the normal quantiles $\Phi^{-1}(p)$, $p\in\Qbar\cap(0,1)\setminus\{\frac12\}$, are
transcendental except for at most one pair $\{p,1-p\}$. For instance, one of $\Phi^{-1}(0.95)$ and $\Phi^{-1}(0.975)$ is
transcendental.
\item $\erfc$ has at most one algebraic zero.
\item The complementary Fresnel integrals $\int_x^\infty\cos t^2\,dt$ and $\int_x^\infty\sin t^2\,dt$ have at most one
algebraic real zero between them.
\end{enumerate}
\end{corollary}

Part (a) answers, up to one possible pair, a question asked on Math StackExchange in 2017 \cite{MSE} (``is $\Phi(q)$
rational for some rational $q\ne0$?''). Theorem~\ref{thm:erf} is a short consequence of Delaygue's linear
independence theorem for values of a hypergeometric E-function at distinct points \cite[Thm.~1.4]{Del22}; we record it
because it seems not to have been stated, and we include a self-contained proof since the same argument is needed for
Gompertz's constant.

For $x>0$ let $\delta(x)=\int_0^\infty e^{-t}(1+xt)^{-1}\,dt$; thus $\delta(1)=0.5963\ldots$ is Gompertz's constant.

\begin{theorem}[Gompertz]\label{thm:gompertz}
Let $x_1,\dots,x_m$ be distinct positive algebraic numbers and let $\rho$ be the rank of the subgroup of
$\RR_{>0}^\times$ they generate. Then at most $1+\rho$ of the numbers $\gamma,\delta(x_1),\dots,\delta(x_m)$ are
algebraic. In particular one of $\delta(1),\delta(2),\delta(4)$ is transcendental, and $\delta(2^k)$ is algebraic for at
most two integers $k$.
\end{theorem}

For $m=1$ and $x_1=1$ this is the statement that one of $\gamma$ and $\delta(1)$ is transcendental, due to Rivoal
\cite[Thm.~2]{Riv12} and the Hessami Pilehroods \cite{HP13}. Rivoal's Theorem~2(ii) is a transcendence-degree statement
at a single algebraic point $z$; the several-point version needs the functional independence of exponential integrals
at several scalings (Proposition~\ref{prop:ein}). In fact we prove a transcendence-degree form
(Theorem~\ref{thm:gompertz2}): over $K=\Qbar(e^\alpha:\alpha\in\Qbar)$, the field generated by
$\gamma,\delta(x_1),\dots,\delta(x_m)$ has transcendence degree at least $m-\rho$. For powers of $2$ this, and hence the
statements about $\delta(1),\delta(2),\delta(4)$ and $\delta(2^k)$, was obtained shortly before us by Yu \cite{Yu1}, in an
AI-produced preprint; the general rank bound and the inclusion of $\gamma$ appear to be new.

\subsection*{Related work}
The transcendence of eigenvalues of a concrete boundary problem via Siegel--Shidlovskii also appears in Lvovsky and
Mangoubi's work on the clamped plate \cite[Cor.~6.4]{LM22}; there all functions involved are E-functions and no
constant has to be eliminated. Bornemann \cite{Bor25} proved the algebraic independence of an Airy function, its
derivative and an antiderivative over $\CC(z)$. Fischler and Rivoal \cite{FR25} study zeros of E-functions, with
results on exponential polynomials conditional on Schanuel's conjecture. Apart from the error function
(Delaygue \cite{Del22}) and the dyadic Gompertz values (Yu \cite{Yu1}), we have not found the statements above in the
literature.

\subsection*{Organisation}
Section~\ref{sec:tools} collects the tools: the Siegel--Shidlovskii theorem, a generic-point lemma, the product lemma
for Galois groups, and Ostrowski's theorem with a Rosenlicht-type lemma. Sections~\ref{sec:airy}--\ref{sec:gompertz}
prove the theorems in the order Airy, annulus, error function, Gompertz. Section~\ref{sec:remarks} discusses
extensions, limits and numerical checks.

\section{Tools}\label{sec:tools}

\subsection{The Siegel--Shidlovskii theorem}
An E-function is a power series $\sum a_nz^n/n!$ with $a_n$ in a number field, such that the house of $a_n$ and a
common denominator of $a_0,\dots,a_n$ grow at most geometrically, and which satisfies a linear differential equation
over $\Qbar(z)$. (This is the strict sense used in \cite{Beu06}; Shidlovskii's theorem holds for Siegel's original,
wider class \cite{Sie29,Shi89}.)

\begin{theoremSS}[Shidlovskii's third fundamental theorem {\cite[Ch.~4, \S4]{Shi89}}; see also {\cite[Thm.~1.1]{Beu06}}]
Let $f_1,\dots,f_N$ be E-functions with Taylor coefficients in a common number field, such that $Y=(f_1,\dots,f_N)^T$ satisfies $Y'=AY$ with $A\in M_N(\Qbar(z))$, and let
$\xi\in\Qbar\setminus\{0\}$ not be a pole of $A$. Then
\[
\trdeg_{\Qbar}\Qbar(f_1(\xi),\dots,f_N(\xi))=\trdeg_{\CC(z)}\CC(z)(f_1,\dots,f_N).
\]
\end{theoremSS}

(The transcendence degree over $\Qbar(z)$ equals the one over $\CC(z)$ because the Taylor coefficients are algebraic.)
An inhomogeneous system $Y'=AY+b$ is covered by adjoining the constant function $1$ to the vector. All our systems
are singular only at $z=0$, and we always evaluate at $\xi=1$.

\begin{lemma}[Generic point]\label{lem:gp}
Let $V\subset\mathbb A^N$ be an irreducible variety of dimension $d$ defined over $\Qbar$, and let $x\in V(\CC)$ with
$\trdeg_{\Qbar}\Qbar(x)=d$. Then every polynomial $P\in\Qbar[X_1,\dots,X_N]$ with $P(x)=0$ vanishes on $V$.
\end{lemma}

We use it in the form: if $P$ has algebraic coefficients and does not vanish identically on $V$, then $P(x)\ne0$.

\begin{proof}
The ideal $\{P:P(x)=0\}$ is prime, contains the prime ideal $I(V)$, and its quotient $\Qbar[x]$ has dimension $d=\dim V$;
hence the two ideals coincide.
\end{proof}

Products of varieties irreducible over $\Qbar$ are irreducible, since $\Qbar$ is algebraically closed.

\subsection{Differential Galois groups}
All functions below are regarded as elements of the field $\mathcal M(D)$ of meromorphic functions on a small disc
$D$ around $z=1$, with fixed branches of $\log z$ and $\sqrt z$ on $D$; since $D$ is connected, all differential
fields below have field of constants $\CC$. We use the following standard facts.
\begin{enumerate}[label=(G\arabic*)]
\item For $a\ne0$ the Airy equation $y''=azy$ has differential Galois group $\SL$ over $\CC(z)$: by scaling it suffices
to take $a=1$, and $y''=zy$ has no Liouvillian solution \cite[\S2.2]{Kov86}, which for an equation in normal form
means that the group is $\SL$ \cite[\S1.4]{Kov86}.
\item For $a\ne0$ and $\nu-\frac12\notin\ZZ$, the Bessel equation $z^2y''+zy'+(a^2z^2-\nu^2)y=0$ has differential Galois
group $\SL$ over $\CC(z)$ \cite{Kol68}. Equivalently (after scaling, $a=1$): the normal form
$u''=((4\nu^2-1)/(4z^2)-1)u$, $u=\sqrt z\,y$, has a Liouvillian solution only for $\nu\in\frac12+\ZZ$
\cite[\S3.2, Ex.~2; \S4.2, Ex.~2]{Kov86}, so its group is $\SL$; the Bessel equation differs from it by the algebraic
factor $\sqrt z$, so its group has identity component $\SL$, and it lies in $\SL$ because the Wronskian is in $\CC(z)$.
\item (Turrittin--Levelt) A differential module over the field of Puiseux series at $\infty$ has a well defined
multiset of exponential parts, and isomorphic modules have the same multiset \cite[\S3.1.2, \S3.2]{vdPS03}. For $y''=azy$ the
exponential parts are $\pm\frac23a^{1/2}z^{3/2}$; for the Bessel equation in (G2) they are $\pm iaz$.
\item The Galois correspondence holds for Picard--Vessiot extensions; a connected semisimple group such as $\SL^m$ has
no quotient isomorphic to $\Ga$; every automorphism of $\slt$ is inner.
\end{enumerate}

\begin{lemma}[Product lemma]\label{lem:product}
Let $M_1,\dots,M_m$ be differential modules of rank $2$ over $\CC(z)$, each with Galois group $\SL$, and assume that
for $i\ne j$ the multisets of exponential parts at $\infty$ of $M_i$ and $M_j$ are different. Then the Galois group of
$M_1\oplus\dots\oplus M_m$ is $\SL^m$.
\end{lemma}

\begin{proof}
Let $H\subset\SL^m$ be the Galois group and $\mathfrak h$ its Lie algebra. Each projection $p_i(H)$ is the Galois group
of $M_i$, namely $\SL$.

\emph{Two factors.} Let $H_{ij}=p_{ij}(H)$ and $\mathfrak h_{ij}=\operatorname{Lie}H_{ij}\subset\slt\oplus\slt$, which
projects onto both factors. Then $\mathfrak k=\mathfrak h_{ij}\cap(0\oplus\slt)$ is an ideal of $\mathfrak h_{ij}$
whose image is an ideal of $\slt$, so $\mathfrak k=0$ or $\mathfrak k=\slt$. In the second case
$H_{ij}=\SL\times\SL$. In the first, $\mathfrak h_{ij}$ is the graph of an automorphism of $\slt$, which is
$\operatorname{Ad}(h)$ for some $h\in\mathrm{GL}_2(\CC)$, and $H_{ij}^\circ=\{(g,hgh^{-1})\}$. Let $Y_i,Y_j$ be
fundamental matrices of $M_i,M_j$. The matrix $\Phi=Y_jhY_i^{-1}$ is invariant under $p_{ij}^{-1}(H_{ij}^\circ)$, a
subgroup of finite index of $H$; let $K'$ be its fixed field in the Picard--Vessiot extension. Then $K'$ is a finite
extension of $\CC(z)$, $\Phi\in\mathrm{GL}_2(K')$, and $\Phi$ is a horizontal isomorphism
$M_i\otimes K'\cong M_j\otimes K'$. Since $K'$ embeds in the field of
Puiseux series at $\infty$, (G3) shows that $M_i$ and $M_j$ have the same exponential parts, a contradiction. Hence
$H_{ij}=\SL\times\SL$ for all $i\ne j$.

\emph{All factors.} We show by induction on $m$ that a Lie subalgebra $\mathfrak h\subset\slt^m$ projecting onto every
pair of factors is all of $\slt^m$. By induction $\mathfrak h$ projects onto the first $m-1$ factors. The ideal
$\mathfrak k=\mathfrak h\cap(0\oplus\dots\oplus0\oplus\slt)$ is again $0$ or $\slt$. If it is $\slt$, then
$\mathfrak h=\slt^m$. If it is $0$, then $\mathfrak h$ is the graph of a surjective homomorphism
$\varphi:\slt^{m-1}\to\slt$; its kernel is a sum of simple factors, so $\varphi=\psi\circ\mathrm{pr}_i$ with $\psi$ an
isomorphism, and then the projection of $\mathfrak h$ to the factors $i,m$ is the graph of $\psi$, contradicting the
first step. Hence $H^\circ=\SL^m$ and $H=\SL^m$.
\end{proof}

This is a variant of the Goursat--Kolchin--Ribet lemma \cite[Prop.~1.8.2]{Kat90}; comparing exponential parts over a finite
extension avoids the discussion of characters.

\subsection{Integrals and exponentials}

\begin{theorem}[Ostrowski \cite{Ost46}, Kolchin {\cite[\S2]{Kol68}}]\label{thm:ost}
Let $K\subset L$ be differential fields with the same algebraically closed field of constants $C$.
\begin{enumerate}[label=(\roman*)]
\item If $u_1,\dots,u_m\in L$ satisfy $u_i'\in K$ and are algebraically dependent over $K$, then
$\sum\lambda_iu_i\in K$ for some $(\lambda_i)\in C^m\setminus\{0\}$.
\item If $y_1,\dots,y_s\in L^\times$ satisfy $y_j'/y_j\in K$ and are algebraically dependent over $K$, then
$\prod y_j^{n_j}\in K$ for some $n\in\ZZ^s\setminus\{0\}$.
\end{enumerate}
\end{theorem}

Part (i) is Ostrowski's theorem; part (ii), the multiplicative analogue, is due to Kolchin.

\begin{lemma}\label{lem:rosenlicht}
Let $k\subset L$ be differential fields such that $L$ has field of constants $\CC$, and let $y_1,\dots,y_s\in L$ be
algebraically independent over $k$ with $y_j'=d_jy_j$, $d_j\in k$. If $f\in k(y_1,\dots,y_s)$ and $f'\in k[y_1^{\pm1},\dots,y_s^{\pm1}]$, then
$f\in k[y_1^{\pm1},\dots,y_s^{\pm1}]$.
\end{lemma}

\begin{proof}
The derivation maps $cy^\alpha$ to $(c'+(\alpha\cdot d)c)y^\alpha$, so it preserves the monomial support of
polynomials in $k[y]$. Write $f=A/(p^eB)$ in lowest terms with $p\in k[y]$ irreducible, not associate to a monomial,
and $p\nmid AB$. Then $f'=(\cdots)/(p^eB)-eAp'/(p^{e+1}B)$, so $p^{e+1}$ divides the reduced denominator of $f'$ unless
$p\mid p'$. In that case $p'=\lambda p$ with $\lambda\in k$, by comparing supports. Normalise a coefficient of $p$, say
at $y^\beta$, to $1$; then $\lambda=\beta\cdot d$, and every other coefficient $c$ of $p$, at $y^\gamma$, satisfies
$c'=((\beta-\gamma)\cdot d)c$. Thus $(cy^{\gamma-\beta})'=0$, so $cy^{\gamma-\beta}\in\CC$, contradicting the algebraic
independence of the $y_j$. Hence the denominator of $f$ is a monomial.
\end{proof}

We apply this with $k=\CC(z)$ or $k=\CC(\sqrt z)$ and $y_j=e^{d_jz}$, where $d_1,\dots,d_s\in\CC$ are linearly
independent over $\QQ$. These exponentials are algebraically independent over $k$: by Theorem~\ref{thm:ost}(ii) a
dependence would give $e^{(n\cdot d)z}\in k$ with $n\ne0$, hence $n\cdot d=0$.

\section{Airy functions}\label{sec:airy}

\subsection{E-functions behind Airy functions}
Let
\[
f(z)={}_0F_1\bigl(;\tfrac23;\tfrac{z^3}9\bigr),\qquad g(z)=z\,{}_0F_1\bigl(;\tfrac43;\tfrac{z^3}9\bigr).
\]
These are the solutions of $y''=zy$ with $f(0)=g'(0)=1$, $f'(0)=g(0)=0$, so $fg'-f'g=1$, and \cite[9.4.1, 9.4.3, 9.2.3--9.2.6]{DLMF}
\begin{equation}\label{eq:aibi}
\Ai=c_1f-c_2g,\qquad\Bi=\sqrt3\,(c_1f+c_2g),\qquad c_1=\frac{3^{-2/3}}{\Gamma(2/3)},\quad c_2=\frac{3^{-1/3}}{\Gamma(1/3)}.
\end{equation}
Since $c_1c_2=\sqrt3/(6\pi)$,
\begin{equation}\label{eq:cross}
\Ai(u)\Bi(v)-\Bi(u)\Ai(v)=\frac1\pi\bigl(f(u)g(v)-g(u)f(v)\bigr).
\end{equation}
The functions $f,g$ have order $3/2$ and are not E-functions in $z$. Put $\zeta=\frac23z^{3/2}$ and
$\mathbb F(t)={}_0F_1(;\frac23;\frac{t^2}4)$, $\mathbb G(t)={}_0F_1(;\frac43;\frac{t^2}4)$. Then $f(z)=\mathbb F(\zeta)$
and $g(z)=z\,\mathbb G(\zeta)$; since $\mathbb F,\mathbb G$ are even, the branch of $z^{3/2}$ is irrelevant. The functions
$\mathbb F,\mathbb G$ are E-functions: the coefficient of $t^{2k}$ is $a_{2k}/(2k)!$ with
$a_{2k}=\binom{2k}k4^{-k}\,k!/(b)_k$, $b\in\{\frac23,\frac43\}$, and the common denominators of $k!/(b)_j$, $j\le k$, grow
at most geometrically by Siegel's lemma for rational $b$ \cite[Teil~I]{Sie29}, \cite[Ch.~5, \S1; Ch.~6, \S2]{Shi89}
(these are Siegel's
functions $K_\lambda$ with $\lambda=\mp\frac13$, at the argument $it$). They satisfy
$y''+\frac{2b-1}ty'-y=0$. For $u\in\CC$ set
\[
M_u=\begin{pmatrix}f(u)&g(u)\\ f'(u)&g'(u)\end{pmatrix}\in\SL(\CC).
\]
If $\omega^3=1$, then $f(\omega z)=f(z)$, $g(\omega z)=\omega g(z)$, $f'(\omega z)=\omega^2f'(z)$ and $g'(\omega z)=g'(z)$.

\begin{proposition}\label{prop:airy}
Let $u,v\in\Qbar\setminus\{0\}$.
\begin{enumerate}[label=(\roman*)]
\item The entries of $M_u$ form a generic point of $\SL$ over $\Qbar$.
\item If $u^3\ne v^3$, the entries of $(M_u,M_v)$ form a generic point of $\SL\times\SL$ over $\Qbar$. In particular
$f(u),f'(u),g(u),f(v),f'(v),g(v)$ are algebraically independent.
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (ii); (i) is the same with one block. Let $\zeta_w=\frac23w^{3/2}$ for $w\in\{u,v\}$, a nonzero algebraic
number. The eight functions $\mathbb F(\zeta_wt)$, $\mathbb F'(\zeta_wt)$, $\mathbb G(\zeta_wt)$, $\mathbb G'(\zeta_wt)$ are
E-functions in $t$ satisfying a block diagonal linear system over $\Qbar(t)$ that is singular only at $t=0$. Their
values at $t=1$ are related to the entries of $M_u,M_v$ by an invertible transformation with algebraic coefficients:
$f(w)=\mathbb F(\zeta_w)$, $g(w)=w\mathbb G(\zeta_w)$, $f'(w)=w^{1/2}\mathbb F'(\zeta_w)$ and
$g'(w)=\mathbb G(\zeta_w)+w^{3/2}\mathbb G'(\zeta_w)$.

To compute the transcendence degree of the functions, substitute $t=z^{3/2}$: then $f(wz)=\mathbb F(\zeta_wt)$,
$g(wz)=wz\,\mathbb G(\zeta_wt)$ and $\frac d{dz}f(wz)=\frac32\zeta_wz^{1/2}\mathbb F'(\zeta_wt)$. Hence, over
$\CC(z^{1/2})=\CC(t^{1/3})$, the eight functions of $t$ generate the same field as the entries of
$M_u(z)$ and $M_v(z)$, where $M_w(z)$ has columns $(f(wz),\frac d{dz}f(wz))^T$ and $(g(wz),\frac d{dz}g(wz))^T$, up to the
algebraic factors $w$. Finite extensions do not change transcendence degrees. The entries of the first row of
$M_w(z)$ are solutions of $y''=w^3zy$, and the second row consists of their derivatives, with Galois group $\SL$ by (G1) and exponential parts $\pm\frac23w^{3/2}z^{3/2}$ by (G3). These
multisets coincide for $u$ and $v$ only if $u^{3/2}=\pm v^{3/2}$, that is $u^3=v^3$. By Lemma~\ref{lem:product} the
Galois group of the sum is $\SL\times\SL$, so the transcendence degree is $6$. By Theorem SS the eight values have
transcendence degree $6$. They lie on $\SL\times\SL$, which is irreducible of dimension $6$, and
Lemma~\ref{lem:gp} applies.
\end{proof}

Proposition~\ref{prop:airy} is in substance an instance of the classical several-point theory of Siegel's functions
$K_\lambda$ \cite[Ch.~6, \S2; Ch.~9]{Shi89}; the proof above via Lemma~\ref{lem:product} is self-contained.

\subsection{Proof of Theorem~\ref{thm:box}}
Put $s=F^{1/3}(x+(G-E)/F)$ with the real cube root. The equation becomes $\psi_{ss}=s\psi$, so
$\psi=A\Ai(s)+B\Bi(s)$, and $\psi'(x)=F^{1/3}\psi_s$. The problem is self-adjoint with real separated boundary
conditions, so $E$ is real. Let $u=s(a)$ and $v=s(b)$. If $E$ is algebraic, so are $u$ and $v$; they are real and $v-u=F^{1/3}(b-a)\ne0$, so $u^3\ne v^3$. Let $w_k=(\alpha_k,\beta_kF^{1/3})$, a nonzero row vector. By
\eqref{eq:aibi}, $(\Ai,\Bi)=(f,g)T$ with $\det T=1/\pi$, so $E$ is an eigenvalue if and only if
\[
P(M_u,M_v):=\det\begin{pmatrix}w_0M_u\\ w_1M_v\end{pmatrix}=0 .
\]
If $u,v\ne0$, then $P$ is a polynomial with algebraic coefficients which does not vanish identically on
$\SL\times\SL$ (take $M_u=I$ and $M_v$ with $w_1M_v$ not proportional to $w_0$), so $P(M_u,M_v)\ne0$ by
Proposition~\ref{prop:airy}(ii) and Lemma~\ref{lem:gp}. If one of $u,v$ is $0$, its matrix is $I$ and the condition
is a polynomial in the other block, not identically zero on $\SL$; Proposition~\ref{prop:airy}(i) applies. \qed

\subsection{Proof of Theorem~\ref{thm:airy}}
Let $\kappa=c_2/c_1$. None of $\Ai(0)=c_1$, $\Ai'(0)=-c_2$, $\Bi(0)=\sqrt3c_1$, $\Bi'(0)=\sqrt3c_2$ vanishes. For
$u\in\Qbar\setminus\{0\}$ the numbers $f(u),g(u),f'(u),g'(u)$ are nonzero by Proposition~\ref{prop:airy}(i), and by
\eqref{eq:aibi}
\begin{align*}
\Ai(u)=0&\iff\kappa=\frac{f(u)}{g(u)}, & \Bi(u)=0&\iff\kappa=-\frac{f(u)}{g(u)},\\
\Ai'(u)=0&\iff\kappa=\frac{f'(u)}{g'(u)}, & \Bi'(u)=0&\iff\kappa=-\frac{f'(u)}{g'(u)}.
\end{align*}
Thus each type $\tau\in\{\Ai,\Bi,\Ai',\Bi'\}$ of zero gives a nonconstant rational function $R_\tau$ on $\SL$ with
$\kappa=R_\tau(M_u)$. Suppose $u$ is an algebraic zero of type $\tau$ and $v$ an algebraic zero of type $\sigma$, with
$(u,\tau)\ne(v,\sigma)$.

Suppose first $u^3\ne v^3$, and write $R_\tau=N_\tau/D_\tau$. Then $N_\tau(M_u)D_\sigma(M_v)-D_\tau(M_u)N_\sigma(M_v)=0$. This
polynomial does not vanish identically on $\SL\times\SL$: at $M_v=I$ it is a nonzero linear combination of $N_\tau$ and
$D_\tau$, which are linearly independent functions on $\SL$. This contradicts Proposition~\ref{prop:airy}(ii) and
Lemma~\ref{lem:gp}.

If $v=\omega u$ with $\omega$ a primitive cube root of unity, write $p=f(u)/g(u)$ and $q=f'(u)/g'(u)$. Then
$f(v)/g(v)=\omega^2p$ and $f'(v)/g'(v)=\omega^2q$, so the relation reads $\pm p=\pm\omega^2p$, $\pm p=\pm\omega^2q$,
$\pm q=\pm\omega^2p$ or $\pm q=\pm\omega^2q$. The first and last force $p=0$ or $q=0$. The middle two say
$fg'=\pm\omega^2f'g$ or $f'g=\pm\omega^2fg'$ at $u$; neither holds at $M=I$, so neither is an identity on $\SL$,
contradicting Proposition~\ref{prop:airy}(i). The case $v=\omega^2u$ is the same with $u,v$ exchanged.

If $u=v$ and $\tau\ne\sigma$, the relation is $p=-p$, $q=-q$, $p=q$ or $p=-q$. The first two are impossible, $p=q$
contradicts $fg'-f'g=1$, and $p=-q$ gives $2f(u)g'(u)=1$, which is not an identity on $\SL$. \qed

\begin{proof}[Proof of Corollary~\ref{cor:airy}]
By scaling $x\mapsto F^{-1/3}x$ we may take $F=1$; the eigenvalues are multiplied by the algebraic number $F^{2/3}$.
The eigenfunctions of $-d^2/dx^2+|x|$ are even or odd; on $x>0$ they are multiples of $\Ai(x-E)$, and the parity
condition is $\Ai'(-E)=0$ or $\Ai(-E)=0$. The bouncer has eigenvalues $E=-a_k$ (Dirichlet) or $-a_k'$ (Neumann), where
$a_k,a'_k$ are the zeros of $\Ai,\Ai'$. Theorem~\ref{thm:airy} applies.
\end{proof}

\section{The annulus}\label{sec:annulus}

\subsection{Removing \texorpdfstring{$\gamma$}{gamma} from \texorpdfstring{$Y_n$}{Yn}}
Let $n\ge0$ be an integer and $H_k=1+\frac12+\dots+\frac1k$. By \cite[10.8.1]{DLMF} and $\psi(k+1)=-\gamma+H_k$,
\begin{equation}\label{eq:Yn}
Y_n(x)=\frac2\pi\Bigl[J_n(x)\Bigl(\log\frac x2+\gamma\Bigr)+S_n(x)\Bigr],
\end{equation}
where
\begin{gather*}
S_n(x)=-\frac12\Bigl(\frac x2\Bigr)^{-n}\sum_{k=0}^{n-1}\frac{(n-k-1)!}{k!}\Bigl(\frac{x^2}4\Bigr)^k
-\frac12\Bigl(\frac x2\Bigr)^nh_n(x),\\
h_n(x)=\sum_{k\ge0}\frac{H_k+H_{n+k}}{k!\,(n+k)!}\Bigl(-\frac{x^2}4\Bigr)^k.
\end{gather*}
From $J_nY_n'-J_n'Y_n=2/(\pi x)$ and the Bessel equation one gets
\begin{gather}
J_nS_n'-J_n'S_n=\frac{1-J_n^2}x,\label{eq:wronskS}\\
x^2S_n''+xS_n'+(x^2-n^2)S_n=-2xJ_n',\label{eq:inhom}\\
S_{n+1}=\frac nxS_n-S_n'-\frac{J_n}x,\qquad S_{n-1}=\frac nxS_n+S_n'+\frac{J_n}x.\label{eq:contig}
\end{gather}
The second equation holds because the Bessel operator maps $J_n\log x$ to $2xJ_n'$; the contiguity relations follow
from $C_{n\pm1}=\frac nxC_n\mp C_n'$ for $C\in\{J,Y\}$ and $\frac\pi2Y_n'=J_n'(\log\frac x2+\gamma)+\frac{J_n}x+S_n'$.
For $r>0$, $\gamma$ cancels in the cross product:
\begin{multline}\label{eq:annulus}
J_n(x)Y_n(rx)-Y_n(x)J_n(rx)\\
=\frac2\pi\Bigl[\log r\cdot J_n(x)J_n(rx)+J_n(x)S_n(rx)-S_n(x)J_n(rx)\Bigr].
\end{multline}
The functions $j_n(x)=(x/2)^{-n}J_n(x)$ and $h_n(x)$ are E-functions: the coefficient of $x^{2k}$ in $h_n$ is
$a_{2k}/(2k)!$ with $|a_{2k}|\le\binom{2k}k4^{-k}(H_k+H_{n+k})$, and a common denominator of $a_0,\dots,a_{2K}$
divides $4^K\operatorname{lcm}(1,\dots,n+K)^{n+1}$. For $n\ge1$ the polynomial part of $S_n$ is not annihilated by
the Bessel operator, and $h_n$ satisfies the inhomogeneous equation
\[
x^2h_n''+(2n+1)xh_n'+x^2h_n=4xj_n'+4nj_n-\frac4{(n-1)!}.
\]
Hence, for $a\in\Qbar\setminus\{0\}$, the vector $(1,j_n(az),j_n'(az),h_n(az),h_n'(az))$ satisfies a linear
differential system over $\Qbar(z)$ singular only at $z=0$, and $(J_n(a),J_n'(a),S_n(a),S_n'(a))$ is obtained from its value at $z=1$ by an
invertible affine transformation with algebraic coefficients.

\begin{proposition}\label{prop:bessel}
Let $a_1,\dots,a_m\in\Qbar\setminus\{0\}$ with $a_i\ne\pm a_j$ for $i\ne j$, and let $n_1,\dots,n_m\ge0$ be integers.
Then the $3m$ numbers $J_{n_i}(a_i),J'_{n_i}(a_i),S_{n_i}(a_i)$ are algebraically independent. Moreover, for any integer
$n'\ge0$, the numbers $J_{n'}(a_i),J'_{n'}(a_i),S_{n'}(a_i),S'_{n'}(a_i)$ lie in the field generated by
$J_{n_i}(a_i),J'_{n_i}(a_i),S_{n_i}(a_i),S'_{n_i}(a_i)$.
\end{proposition}

\begin{proof}
The second statement follows from \eqref{eq:contig}, $J_{n\pm1}=\frac nxJ_n\mp J_n'$, the Bessel equation and
\eqref{eq:inhom}, evaluated at $x=a_i\ne0$.

For the first, let $J_i=J_{n_i}(a_iz)$ and $S_i=S_{n_i}(a_iz)$, and on the disc $D$ around $1$ put
$Y_i=\frac2\pi[J_i(\log z+\log\frac{a_i}2+\gamma)+S_i]$, a solution of the scaled Bessel equation (equal to
$Y_{n_i}(a_iz)$ when $a_i>0$). Let
$E=\CC(z)(J_i,J_i',S_i,S_i':1\le i\le m)$ and $F=\CC(z)(J_i,J_i',Y_i,Y_i':1\le i\le m)$, with $'=d/dz$. The field $E$
is the field generated over $\CC(z)$ by the E-function vectors above, and $F$ is the Picard--Vessiot field of the sum
of the scaled Bessel equations. By (G2), (G3) and Lemma~\ref{lem:product} (the exponential parts $\pm ia_iz$ are
pairwise different), $F$ has Galois group $\SL^m$ and $\trdeg F=3m$. If $\log z$ were in $F$, then $\CC(z)(\log z)$
would be a Picard--Vessiot subextension with group $\Ga$, a quotient of $\SL^m$, contradicting (G4); so
$\trdeg F(\log z)=3m+1$. By the definition of $Y_i$, $E(\log z)=F(\log z)$, and therefore $\trdeg E\ge3m$. On
the other hand \eqref{eq:wronskS} gives $S_i'=(J_i'S_i+(1-J_i^2)/z)/J_i$ (with $'=d/dz$; the factor $a_i$
from the chain rule cancels), so $E$ is generated by the $3m$ functions $J_i,J_i',S_i$, and $\trdeg E=3m$.
By Theorem SS the values at $z=1$ have transcendence degree $3m$. If some $J_{n_i}(a_i)$ vanished, \eqref{eq:wronskS}
would bound the transcendence degree by $3m-1$; so the values $S'_{n_i}(a_i)$ are rational in the others, and the $3m$
numbers in the statement are algebraically independent.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:annulus}}
Separating variables, the Dirichlet eigenfunctions are $Z(k\rho)e^{\pm in\theta}$ with $n\ge0$ and $Z$ a nonzero
cylinder function of order $n$ vanishing at $k$ and $rk$. The eigenvalue is $\lambda=k^2$, which is algebraic if and
only if $k$ is, and the eigencondition is $J_n(k)Y_n(rk)=Y_n(k)J_n(rk)$. For algebraic $k>0$, Siegel's theorem
\cite{Sie29} (or Proposition~\ref{prop:bessel}) gives $J_n(k)J_n(rk)\ne0$, so by \eqref{eq:annulus}, with
$T_n=S_n/J_n$,
\begin{equation}\label{eq:Tn}
k^2\text{ is an eigenvalue in mode }n\iff T_n(k)-T_n(rk)=\log r .
\end{equation}
Let $k_1^2\ne k_2^2$ be algebraic eigenvalues, in modes $n_1,n_2$, with $k_1>k_2>0$. Subtracting the two instances of
\eqref{eq:Tn},
\[
T_{n_1}(k_1)=T_{n_1}(rk_1)+T_{n_2}(k_2)-T_{n_2}(rk_2).
\]
Since $0<r<1$, $k_1\notin\{rk_1,k_2,rk_2\}$. Let $a_1=k_1$ and let $a_2,\dots,a_m$ be the distinct elements of
$\{rk_1,k_2,rk_2\}$; these are distinct positive algebraic numbers. By the second part of
Proposition~\ref{prop:bessel}, the right-hand side lies in the field $L$ generated by the values at $a_2,\dots,a_m$ of
$J_{n},J_n',S_n,S_n'$ for one fixed order at each point. By the first part, $J_{n_1}(k_1),J'_{n_1}(k_1),S_{n_1}(k_1)$ are
algebraically independent over $L$, so $T_{n_1}(k_1)=S_{n_1}(k_1)/J_{n_1}(k_1)\notin L$. This contradiction proves the
theorem. \qed

\begin{remark}
We do not claim that two different modes cannot share a frequency $k$; that is a Bourget-type question for annuli,
and it is irrelevant when eigenvalues are counted as numbers.
\end{remark}

\section{The error function}\label{sec:erf}

We have $\erf(z)=\frac2{\sqrt\pi}\,z\,E(z^2)$ with
\[
E(w)={}_1F_1\bigl(\tfrac12;\tfrac32;-w\bigr)=\sum_{k\ge0}\frac{(-w)^k}{k!\,(2k+1)},\qquad E(w)+2wE'(w)=e^{-w}.
\]
$E$ is an E-function in $w$ (whereas $\erf$ has order $2$ in $z$), and for $c\in\Qbar$ the vector $(1,E(cz),e^{-cz})$
satisfies a linear system over $\Qbar(z)$ singular only at $z=0$.

\begin{proposition}\label{prop:erf}
Let $w_1,\dots,w_m\in\Qbar\setminus\{0\}$ be pairwise distinct. Then $E(w_1),\dots,E(w_m)$ are algebraically independent
over $\Qbar(e^{-w_1},\dots,e^{-w_m})$.
\end{proposition}

\begin{proof}
Let $d_1,\dots,d_s$ be a $\ZZ$-basis of the group $\sum\ZZ w_i\subset\Qbar$; the $d_j$ are algebraic. Let $y_j=e^{d_jz}$
and $k=\CC(\sqrt z)(y_1,\dots,y_s)$, which equals $\CC(\sqrt z)(e^{-w_1z},\dots,e^{-w_mz})$. By the remark after
Lemma~\ref{lem:rosenlicht}, $\trdeg_{\CC(z)}k=s$. Write $e^{-w_iz}=y^{\alpha(i)}$; the exponents $\alpha(i)\in\ZZ^s$ are
pairwise distinct and nonzero. Let $v_i=\sqrt z\,E(w_iz)$. Then $v_i'=e^{-w_iz}/(2\sqrt z)\in k$.

Suppose $\sum\lambda_iv_i=f\in k$. Then $f'=\sum_i\lambda_iy^{\alpha(i)}/(2\sqrt z)$, and Lemma~\ref{lem:rosenlicht} (over
$\CC(\sqrt z)$) gives $f=\sum_\alpha f_\alpha y^\alpha$ with $f_\alpha\in\CC(\sqrt z)$. Comparing the coefficients of
$y^{\alpha(i)}$ gives $f_{\alpha(i)}'-w_if_{\alpha(i)}=\lambda_i/(2\sqrt z)$. With $s=\sqrt z$ and $f_{\alpha(i)}=R(s)$
this reads $R'(s)-2w_isR(s)=\lambda_i$. A pole of $R$ of order $\kappa\ge1$ at a finite point would give a pole of order
$\kappa+1$ on the left, so $R$ is a polynomial, and if $R\ne0$ the left side has degree $\deg R+1\ge1$. Hence $R=0$ and
$\lambda_i=0$. By Theorem~\ref{thm:ost}(i) the $v_i$, and hence the $E(w_iz)$, are algebraically independent over $k$,
so $\trdeg_{\CC(z)}\CC(z)(E(w_iz),e^{-w_iz}:i)=m+s$. By Theorem SS the values at $z=1$ have transcendence degree $m+s$.
Since $e^{-w_i}\in\Qbar(e^{\pm d_1},\dots,e^{\pm d_s})$, the field $\Qbar(e^{-w_1},\dots,e^{-w_m})$ has transcendence
degree at most $s$, and the claim follows.
\end{proof}

In particular $1,E(w_1),\dots,E(w_m)$ are linearly independent over $\Qbar$. This weaker statement, which together
with $E(w)\ne0$ is all we use below, is the case $F_{a,b}={}_1F_1(\frac12;\frac32;\cdot)$ (with $a=(\frac12)$,
$b=(\frac32,1)$) of Delaygue's theorem \cite[Thm.~1.4]{Del22}; so Theorem~\ref{thm:erf} and its corollaries are short
consequences of that theorem. Since $E(w)=e^{-w}{}_1F_1(1;\frac32;w)$, Proposition~\ref{prop:erf} is also close to
the classical results on Siegel's functions $\varphi_\lambda={}_1F_1(1;\lambda+1;\cdot)$ \cite[Ch.~5, \S2]{Shi89}.

\begin{proof}[Proof of Theorem~\ref{thm:erf}]
The set $A=\{z\in\Qbar\setminus\{0\}:\erf(z)\in\Qbar\}$ is symmetric since $\erf$ is odd. For $z\in A$,
$E(z^2)\ne0$ by Proposition~\ref{prop:erf}, so $\erf(z)\ne0$. If $z_1,z_2\in A$ with $z_1^2\ne z_2^2$, then
\[
\frac{\sqrt\pi}2=\frac{z_1E(z_1^2)}{\erf(z_1)}=\frac{z_2E(z_2^2)}{\erf(z_2)}
\]
is a nontrivial $\Qbar$-linear relation between $E(z_1^2)$ and $E(z_2^2)$, contradicting Proposition~\ref{prop:erf}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:erf}]
(a) $\Phi(x)=\frac12(1+\erf(x/\sqrt2))$, and $x/\sqrt2$ is algebraic if and only if $x$ is. If $p\ne\frac12$ is algebraic
and $\Phi^{-1}(p)$ is algebraic, then $\Phi^{-1}(p)\ne0$ belongs to the exceptional pair, and $\Phi^{-1}(1-p)=-\Phi^{-1}(p)$.

(b) If $\erfc(z)=0$ then $\erf(z)=1$, so $z\in A$, while $\erfc(-z)=2\ne0$.

(c) Let $C_1(x)=\int_0^x\cos t^2\,dt$ and $S_1(x)=\int_0^x\sin t^2\,dt$. Then $\int_0^xe^{it^2}dt=xE(-ix^2)$, so
\[
C_1(x)=\frac x2\bigl(E(-ix^2)+E(ix^2)\bigr),\qquad S_1(x)=\frac x{2i}\bigl(E(-ix^2)-E(ix^2)\bigr),
\]
and $C_1(\infty)=S_1(\infty)=\sqrt{\pi/8}$. A real zero of $\int_x^\infty\cos t^2\,dt$ (resp.\ $\int_x^\infty\sin t^2\,dt$)
satisfies $C_1(x)=\sqrt{\pi/8}$ (resp.\ $S_1(x)=\sqrt{\pi/8}$), so $x\ne0$. Let $x_1\ne x_2$ be two algebraic real zeros,
of either kind. If $x_1^2\ne x_2^2$, the four points $\pm ix_1^2,\pm ix_2^2$ are distinct, and equating the two
expressions for $\sqrt{\pi/8}$ is a $\Qbar$-linear relation in which $E(ix_1^2)$ has a nonzero coefficient,
contradicting Proposition~\ref{prop:erf}. If $x_2=-x_1$, then by oddness either $\sqrt{\pi/8}=-\sqrt{\pi/8}$, or
$C_1(x_1)+S_1(x_1)=\frac{x_1}2[(1-i)E(-ix_1^2)+(1+i)E(ix_1^2)]=0$, which is again excluded. Finally a common zero of
both kinds would give $C_1(x)-S_1(x)=\frac x2[(1+i)E(-ix^2)+(1-i)E(ix^2)]=0$.
\end{proof}

\section{Gompertz's constant at several points}\label{sec:gompertz}

Let $\Ein(z)=\sum_{k\ge1}\frac{(-1)^{k+1}z^k}{k\cdot k!}=\int_0^z\frac{1-e^{-t}}t\,dt$, an E-function with
$\Ein'(z)=(1-e^{-z})/z$, and recall $\Ein(z)=\gamma+\log z+E_1(z)$ for $z>0$ \cite[6.2.3, 6.2.4]{DLMF}. The substitution
$t\mapsto t+1/x$ gives $\delta(x)=x^{-1}e^{1/x}E_1(1/x)$, so with $z=1/x>0$
\begin{equation}\label{eq:gomp}
\gamma+\log z=\Ein(z)-\frac{\delta(1/z)\,e^{-z}}z .
\end{equation}
This is Rivoal's identity \cite[Prop.~1(ii)]{Riv12}, $\gamma+\log z=-\mathcal E(-z)-e^{-z}\mathcal G_0(z)$, in our
notation: $\mathcal E(-z)=-\Ein(z)$ and $\mathcal G_0(z)=\int_0^\infty e^{-t}(t+z)^{-1}dt=\delta(1/z)/z$.

Throughout this section $K=\Qbar(e^\alpha:\alpha\in\Qbar)$.

\begin{proposition}\label{prop:ein}
Let $c_1,\dots,c_m\in\Qbar\setminus\{0\}$ be pairwise distinct. Then $\Ein(c_1),\dots,\Ein(c_m)$ are algebraically
independent over $K$.
\end{proposition}

\begin{proof}
An algebraic relation over $K$ involves finitely many exponentials $e^{\beta_1},\dots,e^{\beta_t}$, $\beta_j\in\Qbar$. As
in the proof of Proposition~\ref{prop:erf}, now over $\CC(z)$: let $d_1,\dots,d_s$ be a $\ZZ$-basis of
$\sum\ZZ c_i+\sum\ZZ\beta_j$, $y_j=e^{d_jz}$, $k=\CC(z)(y)$, so $\trdeg_{\CC(z)} k=s$, and write $e^{-c_iz}=y^{\alpha(i)}$ with
distinct nonzero $\alpha(i)$. The functions $u_i=\Ein(c_iz)$ satisfy $u_i'=(1-e^{-c_iz})/z\in k$. If
$\sum\lambda_iu_i=f\in k$, then $f'=(\sum\lambda_i)/z-\sum\lambda_iy^{\alpha(i)}/z$, and Lemma~\ref{lem:rosenlicht} gives
$f=\sum f_\alpha y^\alpha$ with $f_\alpha\in\CC(z)$. The coefficient of $y^0$ gives $f_0'=(\sum\lambda_i)/z$; the derivative
of a rational function has no residue, so $\sum\lambda_i=0$. The coefficient of $y^{\alpha(i)}$ gives
$f_{\alpha(i)}'-c_if_{\alpha(i)}=-\lambda_i/z$; comparing poles, $f_{\alpha(i)}$ is a polynomial, hence so is the left
side, and $\lambda_i=0$. By Theorem~\ref{thm:ost}(i), the $u_i$ are algebraically independent over $k$, so the vector
$(1,\Ein(c_iz),e^{-c_iz},e^{\beta_jz})$, which satisfies a linear system singular only at $0$, generates a field of
transcendence degree $m+s$ over $\CC(z)$. By Theorem SS its values at $z=1$ have transcendence degree $m+s$, while
$\Qbar(e^{-c_i},e^{\beta_j})\subseteq\Qbar(e^{\pm d_1},\dots,e^{\pm d_s})$ has transcendence degree at most $s$.
\end{proof}

For $m=1$, Proposition~\ref{prop:ein} and \eqref{eq:gomp} give Rivoal's theorem \cite[Thm.~2(ii)]{Riv12} for
algebraic $z>0$: the field generated by $\gamma+\log z$, $e^z$ and $\mathcal G_0(z)$ has transcendence degree at least
$2$. Rivoal uses the one-point functional independence of $e^z$ and $\mathcal E(z)$ and remarks \cite[\S5]{Riv12} that
it is not proved in \cite{Shi89}; it is elementary, and we have included the several-point version for completeness.
Proposition~\ref{prop:ein} is also the case $k=1$ of a recent claim of Yu \cite{Yu2} on the functions
$F_k(z)=\sum_{n\ge1}(-1)^{n-1}z^n/(n^kn!)$.

\begin{theorem}\label{thm:gompertz2}
Let $x_1,\dots,x_m$ be distinct positive algebraic numbers and let $\rho$ be the rank of the subgroup of
$\RR_{>0}^\times$ they generate. Then
\begin{gather*}
\trdeg_KK\bigl(\gamma,\delta(x_1),\dots,\delta(x_m)\bigr)\ge m-\rho,\\
\trdeg_KK\bigl(\delta(x_1),\dots,\delta(x_m)\bigr)\ge m-\rho-1 .
\end{gather*}
\end{theorem}

\begin{proof}
Let $z_i=1/x_i$ and let $b_1,\dots,b_\rho$ be a $\ZZ$-basis of the (torsion-free) group generated by the $z_i$; the
$b_j$ are positive algebraic numbers and each $\log z_i$ is an integer combination of $\log b_1,\dots,\log b_\rho$. Since
$z_i,e^{-z_i}\in K$, \eqref{eq:gomp} gives
\begin{multline*}
K\bigl(\Ein(z_1),\dots,\Ein(z_m)\bigr)\\
\subseteq K\bigl(\gamma,\delta(x_1),\dots,\delta(x_m),\log b_1,\dots,\log b_\rho\bigr).
\end{multline*}
The left side has transcendence degree $m$ over $K$ by Proposition~\ref{prop:ein}, so
$\trdeg_KK(\gamma,\delta(x_1),\dots,\delta(x_m))\ge m-\rho$; removing $\gamma$ lowers this by at most $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gompertz}]
If $a$ of the $m+1$ numbers $\gamma,\delta(x_1),\dots,\delta(x_m)$ are algebraic, they lie in $K$, so
Theorem~\ref{thm:gompertz2} gives $m-\rho\le m+1-a$, that is, $a\le1+\rho$. For $x\in\{1,2,4\}$, or for any finite set
of powers of $2$, we have $\rho=1$.
\end{proof}

\begin{remark}
For dyadic points Theorem~\ref{thm:gompertz2} was obtained shortly before this work by Yu \cite{Yu1}: in his notation
the numbers $\Delta(2^j)=\int_0^\infty e^{-t}(2^j+t)^{-1}dt$, $j\in\ZZ$, are algebraically independent over $K$ after the
removal of at most two indices. Since $\delta(2^k)=2^{-k}\Delta(2^{-k})$, the statements about $\delta(1),\delta(2),\delta(4)$
and $\delta(2^k)$ in Theorem~\ref{thm:gompertz} are consequences of his result. The preprints \cite{Yu1,Yu2} are
reported by their author as produced and checked by AI models, without human peer review.
\end{remark}

\section{Remarks and numerical checks}\label{sec:remarks}

\subsection*{Why ``at most one''}
Excluding the last possible algebraic value would require showing that the eliminated constant is not in the field
generated by the E-function values at one point. For instance, if no Dirichlet eigenvalue of the annulus were to be
algebraic, then by \eqref{eq:Tn} the number $\log r$ would never be a difference $T_n(k)-T_n(rk)$ of Bessel quotients
at algebraic points; similarly for $\sqrt\pi$ and $\erf$, or for $c_2/c_1=3^{1/3}\Gamma(2/3)/\Gamma(1/3)$ and the Airy
zeros. Such statements mix periods with E-function values and are beyond the Siegel--Shidlovskii theory; they would
follow from Schanuel-type conjectures (compare \cite{FR25,BKKP}). Mahler's theorem \cite[Thm.~3]{Mah68}, which says
that $T_0(\alpha)$ is transcendental for algebraic $\alpha\ne0$, is the closest unconditional result in this direction.
The box (Theorem~\ref{thm:box}) is the exceptional case in which the constant disappears on its own.

\subsection*{Variants}
The same arguments give the following; we only indicate the changes.
\begin{itemize}
\item \emph{Robin zeros of Airy functions.} For fixed algebraic $(\alpha,\beta)\ne0$, the zeros of $\alpha\Ai+\beta\Ai'$
and of $\alpha\Bi+\beta\Bi'$ contain at most one algebraic number; hence the bouncer with Robin condition
$\psi'(0)=\sigma\psi(0)$, $\sigma$ algebraic, has at most one algebraic eigenvalue. The zero conditions are
$\kappa=\pm R(M_u)$ with $R=(\alpha f+\beta f')/(\alpha g+\beta g')$, and the casework changes in two places. For
$v=\omega u$ the cross-multiplied relations (for instance
$\alpha^2(1-\omega)fg+\alpha\beta(\omega^2-\omega)f'g+\beta^2(\omega^2-1)f'g'=0$) vanish at $M=I$, but they are not
identities on $\SL$ for any $(\alpha,\beta)\ne0$; we checked this in exact arithmetic (\texttt{robin\_casework.py}).
And $u=0$ is a zero exactly when $\kappa=\pm\alpha/\beta$; then $\kappa\in\Qbar$, and a second algebraic zero $v\ne0$
would make $R(M_v)$ algebraic, contradicting Proposition~\ref{prop:airy}(i).
\item \emph{Bessel functions of the second kind.} For rational $\nu$ with $2\nu\notin\ZZ$,
$Y_\nu=(\cos\nu\pi\,J_\nu-J_{-\nu})/\sin\nu\pi$ with algebraic $\cos\nu\pi,\sin\nu\pi$, and
$J_{\pm\nu}(x)=(x/2)^{\pm\nu}j_{\pm\nu}(x)/\Gamma(1\pm\nu)$. Two algebraic zeros eliminate $\Gamma(1-\nu)/\Gamma(1+\nu)$,
and (G2), (G3) and Lemma~\ref{lem:product} provide the independence at two points with distinct squares; so the
positive zeros of $Y_\nu$ and $Y_\nu'$ contain at most one algebraic number. (For complex zeros the case $x_2=-x_1$
needs a separate argument, which we have not written down.)
\item \emph{Neumann and mixed conditions on the annulus.} At a radius with a Neumann condition, $T_n$ is replaced by
$(J_n/x+S_n')/J_n'$; $\gamma$ again cancels and $\log r$ survives, and the block values $J_n,J_n',S_n'$ are again
algebraically independent. For the Neumann problem the eigenvalue $0$ is algebraic, and the statement becomes that at
most one nonzero eigenvalue is algebraic.
\item \emph{Annuli in even dimension $2d$.} The radial equations are Bessel equations of integer order $n+d-1$, and the
proof of Theorem~\ref{thm:annulus} applies verbatim.
\end{itemize}

\subsection*{Numerical checks}
The ancillary scripts (\texttt{code/}) check every identity used, with \texttt{mpmath}. \texttt{check\_identities.py}
verifies \eqref{eq:aibi}--\eqref{eq:cross}, the symmetries under $z\mapsto\omega z$, the Bessel-variable form of $f,g$,
\eqref{eq:Yn}--\eqref{eq:annulus} for $n\le4$, the identities for $E$ and the Fresnel integrals, and \eqref{eq:gomp},
at $60$ digits (largest residual $3\cdot10^{-58}$). \texttt{lattice\_check.py} applies LLL to the monomials of degree at
most $2$ in the values $(M_u,M_v)$ at $u=-1$, $v=-2$, and in the Bessel block values for $n=0,1$ at $23/10$ and $23/20$;
in both cases the integer relations found are exactly those spanned by the two Wronskian relations, as
Propositions~\ref{prop:airy} and~\ref{prop:bessel} predict. It finds no relation of degree at most $3$ among
$E(\frac12),E(1),E(2),e^{-1/2}$ or among $\Ein(1),\Ein(\frac12),\Ein(\frac14),e^{-1/4}$. Finally, none of the numbers
in Table~\ref{tab:num} is a root of a nonzero integer polynomial of degree at most $8$ with coefficients at most $10^6$
in absolute value (\texttt{findpoly}, $120$ digits). These checks are consistent with the theorems; the proofs do not
depend on them.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
$E_1$ for $-\psi''+x\psi$ on $[0,1]$ (Dirichlet) &$10.3685071618\ldots$\\
annulus $r=\frac12$: $k_{0,1}$ and $k_{1,1}$ & $6.2460618391\ldots$, $6.3931567616\ldots$\\
$a_1$, $a_1'$ (zeros of $\Ai$, $\Ai'$) & $-2.3381074104\ldots$, $-1.0187929716\ldots$\\
$b_1$, $b_1'$ (zeros of $\Bi$, $\Bi'$) & $-1.1737132227\ldots$, $-2.2944396826\ldots$\\
$\Phi^{-1}(0.975)$, $\Phi^{-1}(0.95)$ & $1.9599639845\ldots$, $1.6448536269\ldots$\\
first zero of $\int_x^\infty\cos t^2\,dt$ & $1.8087658353\ldots$\\
$\delta(1)$, $\delta(2)$ & $0.5963473623\ldots$, $0.4614553162\ldots$\\
$\delta(4)$ & $0.3352213612\ldots$\\
\bottomrule
\end{tabular}
\caption{Numbers tested for small algebraic relations.}\label{tab:num}
\end{table}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Beu06}
Frits Beukers, \emph{A refined version of the {S}iegel--{S}hidlovskii theorem},
  Ann. of Math. (2) \textbf{163} (2006), no.~1, 369--379.

\bibitem{BKKP}
Gal Binyamini, Avner Kiro, Gady Kozma, and Jonathan Pila, \emph{Counting
  {B}essel zeros and applications}, arXiv:2610.28477, 2026.

\bibitem{Bor25}
Folkmar Bornemann, \emph{Algebraic independence of an {A}iry function, its
  derivative, and antiderivative}, Elem. Math., published online 2026,
  doi:10.4171/em/595; arXiv:2502.11852, 2026.

\bibitem{Del22}
\'Eric Delaygue, \emph{A {L}indemann--{W}eierstrass theorem for {E}-functions},
  J. Reine Angew. Math. \textbf{820} (2025), 75--85, arXiv:2210.12046; theorem
  numbers as in arXiv v2.

\bibitem{DLMF}
\emph{{NIST} {D}igital {L}ibrary of {M}athematical {F}unctions},
  \url{https://dlmf.nist.gov/}, F.~W.~J. Olver et al., eds.

\bibitem{FR25}
St\'ephane Fischler and Tanguy Rivoal, \emph{Zeros of {E}-functions and of
  exponential polynomials defined over $\overline{\mathbb q}$}, Rend. Circ.
  Mat. Palermo (2) \textbf{75} (2026), no.~6, Paper No. 158, arXiv:2503.20345.

\bibitem{HP13}
Khodabakhsh Hessami~Pilehrood and Tatiana Hessami~Pilehrood, \emph{On a
  continued fraction expansion for {E}uler's constant}, J. Number Theory
  \textbf{133} (2013), no.~2, 769--786.

\bibitem{Kat90}
Nicholas~M. Katz, \emph{Exponential sums and differential equations}, Annals of
  Mathematics Studies, vol. 124, Princeton University Press, Princeton, NJ,
  1990.

\bibitem{Kol68}
E.~R. Kolchin, \emph{Algebraic groups and algebraic dependence}, Amer. J. Math.
  \textbf{90} (1968), no.~4, 1151--1164.

\bibitem{Kov86}
Jerald~J. Kovacic, \emph{An algorithm for solving second order linear
  homogeneous differential equations}, J. Symbolic Comput. \textbf{2} (1986),
  no.~1, 3--43.

\bibitem{LM22}
Yuri Lvovsky and Dan Mangoubi, \emph{Bounded multiplicity for eigenvalues of a
  circular vibrating clamped plate}, J. Differential Geom. \textbf{121} (2022),
  no.~2, 369--383.

\bibitem{Mah68}
Kurt Mahler, \emph{Applications of a theorem by {A}. {B}. {S}hidlovski}, Proc.
  Roy. Soc. London Ser. A \textbf{305} (1968), no.~1481, 149--173.

\bibitem{MSE}
\emph{Is $\phi(q)$ rational for some $q\in\mathbb{Q}^*$, where $\phi$ is the
  standard normal {CDF}?}, Mathematics Stack Exchange, question 2248589, 2017.

\bibitem{Ost46}
Alexandre Ostrowski, \emph{Sur les relations alg\'ebriques entre les
  int\'egrales ind\'efinies}, Acta Math. \textbf{78} (1946), 315--318.

\bibitem{Riv12}
Tanguy Rivoal, \emph{On the arithmetic nature of the values of the gamma
  function, {E}uler's constant, and {G}ompertz's constant}, Michigan Math. J.
  \textbf{61} (2012), no.~2, 239--254.

\bibitem{Shi89}
Andrei~Borisovich Shidlovskii, \emph{Transcendental numbers}, de Gruyter
  Studies in Mathematics, vol.~12, Walter de Gruyter, Berlin, 1989.

\bibitem{Sie29}
Carl~Ludwig Siegel, \emph{\"{U}ber einige {A}nwendungen diophantischer
  {A}pproximationen}, Abh. Preu{\ss}. Akad. Wiss., Phys.-Math. Kl. (1929),
  no.~1, 1--70, Reprinted in Gesammelte Abhandlungen I, Springer, 1966,
  209--266, doi:10.1007/978-3-662-28697-5\_16.

\bibitem{vdPS03}
Marius van~der Put and Michael~F. Singer, \emph{Galois theory of linear
  differential equations}, Grundlehren der mathematischen Wissenschaften, vol.
  328, Springer, Berlin, 2003.

\bibitem{Yu2}
Yi~Yu, \emph{{E}uler--{G}ompertz transcendence problem: algebraic independence
  for {$F$} values and cofinite dyadic subfamilies}, Zenodo preprint,
  doi:10.5281/zenodo.24801598, 2026, AI-produced; no human peer review.

\bibitem{Yu1}
\bysame, \emph{The {E}uler--{G}ompertz transcendence problem ({OEIS}
  {A073003}): a two-exception theorem for dyadic shifts}, Zenodo preprint,
  doi:10.5281/zenodo.24710307, 2026, AI-produced; no human peer review.

\end{thebibliography}
\end{document}